\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=7mm,footskip=31pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr}
\usepackage[hidelinks,pdfauthor={Ce Shen (contributor)},pdfsubject={Mathematics preprint. AI-led research and writing.},pdftitle={Invariant vertex covers at fixed group order and large girth}]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\key}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\Z}{\mathbb Z}\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}\newcommand{\A}{\mathcal A}\newcommand{\B}{\mathcal B}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\unit}[1]{\{1,\ldots,#1\}}

\title{\vspace{-1.6em}Invariant vertex covers at fixed group order\\and large girth}
\author{\normalsize Contributed by \textbf{Ce Shen} \enspace$\cdot$\enspace GridLab, independent research project\\[-1pt]
\small \href{mailto:ceshen.research@gmail.com}{ceshen.research@gmail.com} \enspace$\cdot$\enspace \href{https://orcid.org/0009-0005-7468-0103}{ORCID 0009-0005-7468-0103}}
\date{\vspace{-.6em}\small Preprint \enspace$\cdot$\enspace AI-led research and writing \enspace$\cdot$\enspace No external peer review}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
For a finite $r$-partite hypergraph, let $\tau$ be its vertex cover number and let $\tau_G$ be the minimum size of a cover invariant under a group $G$ preserving each part. Fix $r\ge3$ and $N\ge2$, and put $s=\lceil 2(N-1)/r\rceil$. Over all such hypergraphs and groups of order $N$, the maximum of $\tau_G/\tau$ is $2N(rs-N+1)/(rs(s+1))$. A free cyclic action attains it. We prove this by realizing an integer covering problem on exactly $N$ sheets. Equality constrains the sizes of the positive label classes and determines the minimum number of vertices, with one exceptional parameter pair. In three parts the two groups of order nine both attain $10/7$. For $3$-uniform examples without a girth restriction, the minimum orders are $270$ for $C_9$ and $540$ for $C_3\times C_3$. We also construct bounded-degree examples of arbitrarily large girth. For uniform hypergraphs whose edges meet each vertex orbit at most once, one equivariant projection preserves all optimal integer covers simultaneously for every subgroup and every vector of nonnegative integer edge demands.
\end{abstract}

\section{Introduction}\label{intro}
If a cover has to respect the symmetries of a hypergraph, selecting one vertex may force the selection of its entire orbit. How expensive can this be if we prescribe the order of the acting group? Klyachko and Luneva \cite{KL} bounded the cost of symmetry by the rank. For part-preserving actions, Klyachko and Terekhov \cite{KT} proved the multipartite bound $r/2$ and asked whether the ratio can approach $3/2$ in three parts. We give the exact finite-order bound and study the size and structure of examples attaining it.

All hypergraphs are finite and have at least one edge and no empty edge. An $r$-partite hypergraph has specified parts $V_1,\ldots,V_r$. Each edge meets each part at most once. We allow edges to be nested and to miss parts. In the $r$-uniform case every edge meets every part. All actions in the extremal problems are by automorphisms preserving each part individually. They need not be faithful. An action is \emph{free} if all vertex stabilizers are trivial.

Write $\tau(H)$ for the minimum size of a vertex set meeting every edge and $\tau_G(H)$ for the minimum size of such a set that is a union of $G$-orbits. The $N$-fold transversal number with multiplicities \cite{NP} is
\[
 \tau_N(H)=\min\Bigl\{\sum_v a_v \,\Bigm|\,
 a_v\in\Z_{\ge0},\ \sum_{v\in e}a_v\ge N\ \text{for every }e\Bigr\}.
\]
Thus $\tau_N(H)/N$ is the fractional cover optimum with coordinates restricted to multiples of $1/N$. One may cap each label at $N$.

\newpage
\begin{thm}[Fixed order]\label{main}
For integers $r\ge3$ and $N\ge2$, put
\[
 s=\left\lceil \frac{2(N-1)}r\right\rceil,\qquad B=rs-N+1 .
\]
Then
\[
 \max_{H,G:\,|G|=N}\frac{\tau_G(H)}{\tau(H)}
 =\max_H\frac{N\tau(H)}{\tau_N(H)}
 = C(r,N):=\frac{2NB}{rs(s+1)} .
\]
Both maxima range over $r$-partite hypergraphs. Each is attained by $r$-uniform examples of arbitrarily large Berge girth with maximum degree bounded in terms of $r,N$ alone. The first maximum can be attained with a free cyclic action.
\end{thm}

The two hypergraphs may differ. For a \emph{prescribed} group $G$ write
$R_r(G)=\sup_H\tau_G(H)/\tau(H)$, where the action also varies.
Theorem~\ref{main} identifies the largest $R_r(G)$ among groups of order $N$.
Section~\ref{specified} gives a finite optimization problem for each $G$ and shows that $R_r(G)$ tends to $r/2$ uniformly as $|G|$ grows for fixed $r$.

For $N=rk+1$, $k\ge1$, the formula reads
\[
 C(r,rk+1)=\frac{rk+1}{2k+1}=\frac r2-\frac{r-2}{4k+2}.
\]
Taking $r=3$ and $4k+2>1/\varepsilon$ answers the question in \cite[\S4]{KT}. Only the lower-bound construction is needed for this implication. For the general sharpness question see also Terekhov \cite[p.~50, after Theorem~4.1.1]{Ter}.

\lead{What the finite order adds}
The qualitative conclusion can also be deduced from older methods. Here is a covering version of the coordinate-permutation construction of Ene, Vondr\'ak and Wu \cite[Thm.~6.1]{EVW}. Let $x$ be an optimal rational fractional cover of a hypergraph $F$, with $0\le x_v\le1$ and common denominator $M$. Above each $v$ use one vertex for each permutation $\sigma\in S_M$, labeled by $\sigma(\{1,\ldots,Mx_v\})$. Lift an edge in all ways whose labels cover $\{1,\ldots,M\}$. Such choices exist since the label sizes sum to at least $M$. Left multiplication acts transitively on each fibre. An invariant cover therefore costs at least $M!\,\tau(F)$, with equality by taking entire fibres. Labels containing $1$ give a cover of size $M!\sum_v x_v$. Using the examples of Aharoni, Holzman and Krivelevich \cite{AHK}, also described in \cite[Appendix A]{GSS}, yields the limiting ratio, with a group of order $M!$.

The denominator upper bound follows from multipartite threshold rounding \cite{AHK} and discrete joint mixability \cite[Prop.~15 and proof of Thm.~16]{PRL}. For the lower bound we adapt Example~2 of \cite{AHK}. With $s$ positive levels their integer edge threshold is $\lceil rs/2\rceil$. When $rs\in\{2N-1,2N\}$ it already equals $N$. Our choice of threshold $N$ works throughout, and we also control the number of zero labels. Our proof specifies a joint distribution because its support controls equality. Lemma~\ref{cycle} realizes both covering identities on the same $N$ sheets with a free cyclic action. The graph-cover construction of Ruozzi and Tatikonda \cite[arXiv, Thm.~VII.2 and Appendix~D]{RT} already uses a common denominator of consistent local marginals. In the packing and covering setting, Even and Halabi \cite[Thm.~9 and Cor.~11]{EH} realize a rational assignment on some finite lift and can increase its girth. Related constructions use cyclic shifts in facility location \cite[Def.~20 and Lemma~25]{ENN} and prescribed fibre counts for efficient domination in graph covers \cite[Thm.~2.3]{BBHK}. Daboul, Held and Vygen \cite[proof of Thm.~13]{DHV} also use continuous thresholds in independent blocks of two or three to refine fractional rounding for at least four parts.

\lead{Structure and sparsity}
Theorem~\ref{minimum} gives the two minimum sizes at equality, according to whether edges may miss parts. The proof combines exchanges of threshold values with orbit divisibility. Theorems~\ref{odd} and~\ref{nine} show how specifying the group can change the minimum. There is no girth condition in these size problems.

The girth assertion in Theorem~\ref{main} uses only the simultaneous scaling of two optimum values. The transfer theorem in Section~\ref{sparse} also identifies every minimizer. For example, $m$ disjoint copies of a single two-vertex edge multiply its minimum cover size by $m$ but yield $2^m$ optimal covers. Just two are pullbacks. Theorem~\ref{transfer} prevents such extra optima and controls the distance of a nearly optimal labeling to a pullback. These requirements are distinct even for connected graphs.

\section{Cyclic realization and the sharp constant}\label{constant}

\begin{lem}\label{cycle}
For every finite hypergraph $F$ and integer $N\ge2$ there is a hypergraph $\widetilde F$ with a free action of the cyclic group $C_N$ such that
\[
 \tau(\widetilde F)=\tau_N(F),\qquad \tau_{C_N}(\widetilde F)=N\tau(F).
\]
The construction preserves uniformity and pulls back any part structure.
\end{lem}
\begin{proof}
Choose optimal $N$-fold labels $a_v\le N$. Replace $v$ by $(v,t)$ for $t\in\Z/N\Z$. Choose one ordering $(v_1,\ldots,v_k)$ of each edge. Include the $N$ edges
\[
 \left\{\left(v_i,t+\sum_{j<i}a_{v_j}\right):1\le i\le k\right\},
 \qquad t\in\Z/N\Z .
\]
Simultaneous translations are free on vertices. An invariant cover consists of all fibres over a cover of $F$, giving the second identity.

Associate to $(v,t)$ the cyclic interval $t,t+1,\ldots,t+a_v-1$, empty if $a_v=0$. Select vertices whose interval contains zero. The intervals on a lifted edge concatenate to length at least $N$. This covers every edge at cost $\sum_v a_v$. Conversely, if a cover takes $c_v$ vertices above $v$, count its hits, with multiplicity, on the $N$ lifts of an edge $e$. Each copy of each endpoint occurs exactly once, so $\sum_{v\in e}c_v\ge N$. This proves the first identity.
\end{proof}

\subsection{Rounding}
For the rounding argument put
\[
 d=1+\left\lfloor\frac{2(N-1)}r\right\rfloor,\quad
 \ell=2(N-1)-r(d-1),\quad D=rd-N+1.
\]
Thus $0\le\ell<r$, and $s=d$ unless $\ell=0$, when $s=d-1$. Write $U_u$ for the uniform distribution on $\{0,\ldots,u\}$. The next lemma follows from the uniform mixability criterion and its discrete version \cite[Prop.~15 and proof of Thm.~16]{PRL} by a random permutation of the coordinates. Their endpoints sum to $2(N-1)$ and none exceeds $N-1$. Zero endpoints can be fixed. For the equality argument we use the particular support below.

\begin{lem}\label{mix}
There exist nonnegative integer thresholds $T_1,\ldots,T_r$ with constant sum $N-1$ and common marginal
\[
 \frac{r-\ell}{r}\,U_{d-1}+\frac{\ell}{r}\,U_d.
\]
\end{lem}
\begin{proof}
Make a list of $r-\ell$ endpoints $d-1$ and $\ell$ endpoints $d$. Their sum is $2(N-1)$, so the odd endpoint occurs an even number of times. Pair equal endpoints $u$ using $(X,u-X)$ with $X\sim U_u$. For even $r$ this suffices. All blocks will be sampled independently.

For odd $r$, first reserve one even endpoint $u=2b$. Both remaining multiplicities are even. Reserve two equal endpoints $u+\delta$, where $\delta\in\{-1,0,1\}$, and pair the rest. Start the triple with
\[
 X\sim U_{2b},\qquad Y=(X+b)\bmod(2b+1),\qquad Z=3b-X-Y .
\]
As $X$ increases, $Z$ runs through descending evens and then descending odds. Thus each coordinate is uniform. Keep the triple if $\delta=0$. For $\delta=1$, increment one coordinate, choosing a coordinate of current value $x$ with probability $(x+1)/(3b+3)$. For $\delta=-1$, decrement one with probability $x/(3b)$, where $b\ge1$. The probabilities sum to one and the resulting sum is $3b+\delta$.

For addition, the mass at each $0\le j\le u$ after the move is $(1-1/(3b+3))/(u+1)$, by subtracting outflow and adding inflow. The mass at $u+1$ is $1/(3b+3)$. For subtraction the mass at each $0\le j<u$ is $(1+1/(3b))/(u+1)$. The remaining mass at $u$ in the subtraction case is $1/[3(u+1)]$. In the triple each resulting marginal is $\frac13 U_u+\frac23 U_{u+\delta}$. Finally permute \emph{all} positions uniformly. Only the common marginal after this permutation is asserted.
\end{proof}

\lead{Rounding} Each atom has mass at most
\[
 p=\frac{r-\ell}{rd}+\frac{\ell}{r(d+1)}
   =\frac1d-\frac{\ell}{rd(d+1)}=\frac{2D}{rd(d+1)}.
\]
For any feasible labels $a$, take $Y=\bigcup_{i=1}^r\{v\in V_i:a_v>T_i\}$. The labels on any missed edge would sum to at most $\sum_i T_i=N-1$, even if it skips parts. Hence $\tau\le\E|Y|\le p\sum_v a_v$. Optimal labels give $\tau\le p\tau_N$.

For a minimum ordinary cover $X$ put $S_v=\{g\in G:v\in gX\}$ and $a_v=|S_v|$. Since $S_{gv}=gS_v$, these labels are constant on orbits, sum to $N|X|$, and are feasible since each $gX$ covers. Now $Y$ is invariant and $\tau_G\le Np\tau$. Since $D/[d(d+1)]=B/[s(s+1)]$ also when $\ell=0$, this proves both upper bounds.

At every finite order $C(r,N)<r/2$, since
\[
 r^2 d(d+1)-4ND=(rd-2N+1)^2+(r-2)rd-1>0.
\]
Also $d=2N/r+O_r(1)$, so $C(r,N)\to r/2$ as $N\to\infty$.

\subsection{Sharpness}\label{sharp}
We adapt the threshold examples of \cite{AHK}. In each part place one vertex of each label $1,\ldots,s$. For the uniform version add $B-s$ zeros per part. This is possible because $s\le N-1\le B$. Use all partial transversals of label sum at least $N$ in the first version. In the uniform version require full transversals with the same lower bound on the sum. Denote either base by $F$. The all-$s$ tuple is an edge since $rs\ge 2(N-1)\ge N$.

For a cover of $F$, let $u_i$ be the largest missed label of part $i$, or zero if it misses no vertex there. In the partial version the positive maxima give a missed edge if $\sum_i u_i\ge N$. In the uniform version a whole part already costs $B$, and otherwise each maximum is realized by a missed vertex. In either case, unless a whole part has already given the desired uniform bound, the sum of the maxima is at most $N-1$. All vertices of positive label exceeding their part maximum are selected, giving a cost of at least $rs-(N-1)=B$. The displayed labels have total $W_0=rs(s+1)/2$. Hence
\[
 B\le\tau(F)\le p\tau_N(F)\le pW_0=B.
\]
Lemma~\ref{cycle} now gives $\tau(\widetilde F)=W_0$ and $\tau_{C_N}(\widetilde F)=NB$. This proves Theorem~\ref{main} without the girth condition. For $r=3,N=5$, the uniform base has labels $0,0,1,2,3$ per part and $41$ edges. Its lift has $205$ edges and cover numbers $18$ and $25$. For an independent finite check, order the endpoints by part. At any fixed residue of the last part, the neighborhoods in the first two parts are nested in label order, since changing the last label does not affect the shifts. In a minimum cover the chosen labels there form an upper segment with the two zeros tied. Otherwise one selected vertex is redundant. This leaves $5^5=3{,}125$ profiles. For each profile a matching among the residual pairs certifies the required lower bound (Supplement~S1).

\section{Equality and the minimum number of vertices}\label{equality}

For nonnegative integer labels $a$ with $\sum_{v\in e}a_v\ge N$ on every edge, write $W=\sum_v a_v$. Use either of the following conventions throughout one application. In the ordinary problem set $b=\tau$. In the invariant problem require the labels to be constant on orbits and set $b=\tau_G$. In both cases let $Y(T)$ denote the rounded cover from Lemma~\ref{mix}.

\begin{prop}[Exact deficit]\label{deficit}
The two nonnegative contributions to the slack are
\[
 pW-b=\sum_{v:a_v>d}(p a_v-1)+\E\bigl(|Y(T)|-b\bigr).
\]
Consequently $pW=b$ if and only if every label is at most $d$ and every threshold tuple of positive probability gives an optimal cover in the chosen problem.
\end{prop}
\begin{proof}
The mass at each $0,\ldots,d-1$ is $p$. A vertex with label $a_v\le d$ is therefore selected with probability $pa_v$. For $a_v>d$ the probability is one. Moreover
\[
 (d+1)p-1=\frac{r-\ell}{rd}>0 .
\]
Summing the selection probabilities proves both assertions.
\end{proof}
For instance, by Markov's inequality, if $\tau_G/\tau\ge C(r,N)-\eta$, then for \emph{every} minimum ordinary cover $X$ the orbit counts from Section~\ref{constant} obey
\[
 \big|\{v:a_v>d\}\big|\le\frac{rd}{r-\ell}\eta\,\tau,\qquad
 \Pr\big\{|Y(T)|\ge \tau_G+u\big\}\le\frac{\eta\,\tau}{u}\quad(u>0).
\]
These estimates concern labels and rounded covers. They do not assert that a near-extremal hypergraph is close to the examples of Section~\ref{sharp}.

\begin{cor}[Rigidity of the positive layers]\label{profiles}
Let $c_{i,j}$ count vertices of label $j$ in part $i$. Suppose $pW=b$. Put $t_i=c_{i,d}$ for $\ell=0$ and $t_i=0$ otherwise.

Outside $(r,N)=(3,4)$ the counts $c_{i,j}$, $1\le j\le s$, all equal a single positive integer $c$. Then $t_i\le c$.

At $(3,4)$ the counts $c_{i,1}=c_1$ and $c_{i,2}=c_2$ are independent of $i$ and $t_i\le c_1\le c_2$.
\end{cor}

\begin{proof}

If a supported tuple has $T_i=u$ and $T_k=v\ge1$ in distinct parts, replacing these by $u+1,v-1$ gives another cover. Its cost cannot decrease, so
\[
 c_{i,u+1}\le c_{k,v}. \tag{1}
\]
The altered tuple need not be supported. Only the original tuple must be optimal. Its sum is still $N-1$, and its cost changes by $c_{k,v}-c_{i,u+1}$. In the triple of Lemma~\ref{mix} write $2h$ for the reserved even endpoint.

\key{At least four parts.} There are at least two independent blocks. By the construction in Lemma~\ref{mix}, each block supplies every integer from zero to its largest endpoint. One supplies any $v\in\unit{s}$ and a different one supplies any $u\in\{0,\ldots,s-1\}$, since every block reaches at least $s-1$ and some block reaches $s$. Permute these entries into parts $k$ and $i$ respectively and apply (1). For the reverse inequality use a fresh tuple, placing $u+1$ in a block reaching $s$ and $v-1$ in another block. Permute these values into parts $i,k$ respectively. Compare two levels of a single part via a different part.

\key{Three parts and $\ell>0$.} The triple has $\delta=\pm1$. For $\delta=1$, conditional on the same $(X,Y,Z)$, adding one to $X$ or to $Y$ gives two optimal covers. Hence
$c_{i,X+1}=c_{k,Y+1}$ for every $i\ne k$. For $\delta=-1$, subtracting gives $c_{i,X}=c_{k,Y}$ whenever $X,Y>0$. For $h>0$ the shift by $h$ is a single cycle modulo $2h+1$. For subtraction, deleting zero leaves a connected path. Each neighboring pair gives equality across arbitrary distinct parts, hence also within a level by using a common third part. For $h=0$ there is just one level and the addition argument applies directly.

\key{Three parts and $\ell=0$.} Now $d=2h+1$, $N=3h+1$, $h\ge1$. Let $f_i(u)$ count labels above $u$ in part $i$. Swapping $X,Y$ between any two parts in a supported tuple gives $f_i(X)-f_k(X)=f_i(Y)-f_k(Y)$. The same cycle shows $f_i-f_k$ is constant on $0,\ldots,2h$. Taking differences gives common counts $c_j$ across parts for $1\le j\le 2h$.

Put $u=j-1$ in (1). Either neighbor $v=u\pm h\bmod d$ is possible. Excluding zero, we have $c_j\le c_v$ along the directed steps $j\to j+h,j+3h\bmod d$, since $-1\equiv2h\pmod d$. In coordinates $j=kh\bmod d$ these steps are $+1,+3$ on residues with zero deleted. For $d\ge5$ the chain $1\to2\to\cdots\to d-1$ and the edges $d-2\to1$, $d-1\to2$ give strong connectivity. For $d=3$ we only need $c_1\le c_2$, obtained from $(u,v)=(0,2)$.

\key{Top level.} If $\ell=0$, the pair $(s,1)$ is available for $r\ge4$ by independence and for $(3,4)$ from $(0,1,2)$. For $r=3$, $h\ge2$, use $(s,h)$ from $(X,Y,Z)=(h,2h,0)$. Thus $t_i\le c$ or, in the exception, $t_i\le c_1$. Nonempty edges exclude $c=0$ in the regular cases. \end{proof}

\subsection{Minimum size}
\begin{thm}\label{minimum}
For $r\ge3$ and $N\ge2$, call an instance extremal if $\tau_G/\tau=C(r,N)$. Among all extremal instances with $|G|=N$, the minimum numbers of vertices are as follows.

\begin{center}
\begin{tabular}{@{}lcc@{}}\toprule
& Partial transversals allowed & Full transversals only \\\midrule
$(r,N)\ne(3,4)$ & $rNs$ & $rNB$ \\
$(r,N)=(3,4)$ & $6$ & $12$ \\\bottomrule
\end{tabular}
\end{center}
A cyclic group suffices in every case. Here $1\le s<N$ and $B\ge N-1\ge s$.

\end{thm}
\begin{proof}

Use $S_v=\{g:v\in gX\}$ from a minimum cover $X$. Thus $S_{gv}=gS_v$, $a_v=|S_v|$ and $\bigcup_{v\in e}S_v=G$ on every edge. At equality $pW=\tau_G$. The stabilizer of $v$ preserves $S_v$ by left multiplication and acts freely on $G$ itself. Its order divides both $N$ and $a_v$. Outside $(3,4)$, level one within any part is therefore a nonempty union of free orbits. In particular $N\mid c$. Here $c>0$ by Corollary~\ref{profiles}, so $c\ge N$. The positive layers and $b=pW$ give
\[
 |V(H)|\ \ge\ rsc+\sum_i t_i,\qquad
 b=\tau_G=Bc+\sum_i t_i.
\]
Indeed, if $\ell=0$ then $p=1/d$ and the top level contributes exactly $\sum_i t_i$. In the uniform case every part is an invariant cover, so $|V(H)|\ge rb$. This proves both bounds. Equality in either size bound forces $c=N$ and every $t_i=0$. At the full-transversal minimum, each part has exactly $NB$ vertices, including $N(B-s)$ of label zero.

For $(3,4)$, $b=c_1+2c_2+\sum_i t_i$ and $t_i\le c_1\le c_2$. Thus $c_2>0$, and each orbit at level two has size two or four. Hence $|V(H)|\ge 3c_2\ge6$ and $b\ge4$, giving at least $12$ vertices in the uniform case.

The cyclic lifts in Section~\ref{sharp} have $rNs$ and $rNB$ vertices. At $(3,4)$ use the $(3,2)$ examples via $C_4\to C_2$. Both constants equal $4/3$ and the sizes are $6$ and $12$. The twelve-vertex example of Klyachko and Terekhov \cite[\S4]{KT} also suffices in the uniform case via the same quotient. Its underlying six-cycle with the half-turn gives the partial example.
\end{proof}

\newpage\subsection{The exceptional pair}
An action is \emph{faithful} if the only element fixing every vertex is the identity. Outside $(3,4)$ level one already forces faithfulness at equality.
\begin{prop}\label{four}

At $(r,N)=(3,4)$, the minimum vertex counts for extremal instances are as follows. Write $V_4=C_2\times C_2$.
\begin{center}\renewcommand{\arraystretch}{1.14}
\begin{tabular}{@{}lcc@{}}\toprule
Group and action & Partial allowed & Full only \\\midrule
Either group, arbitrary action & 6 & 12\\
$V_4$, faithful & 8 & 12\\
$C_4$, faithful & 10 & 14\\
Either group, free & 12 & 24\\\bottomrule
\end{tabular}\end{center}

\end{prop}
\begin{proof}

Use the notation of Corollary~\ref{profiles}. If $c_2\ge4$, then the positive labels alone give at least $12$ vertices. In the uniform case each part has at least $b\ge2c_2\ge8$ vertices. Under a free action $4\mid c_2$, so these bounds always apply.

Otherwise $c_2=2$ since every orbit at level two has even size. As $4\mid c_1$ we have $c_1=t_i=0$ and $b=4$. The two positive vertices of each part form a single orbit. Their stabilizer is the same order-two subgroup within that part, as both groups are abelian. The label set $S_v$ of either vertex is a coset of that subgroup.

Select just the two positive vertices in the third part. The selection costs less than $b$, so some edge misses it. The two other parts must then supply complementary two-element labels, forcing the same subgroup in both. Indeed, the complement of a coset of an index-two subgroup is its other coset. The setwise stabilizers are equal and coincide with the vertex stabilizers, since both have order two. Repeating with the parts permuted gives a common kernel on all positive vertices. To act faithfully, $V_4$ needs at least one more nontrivial orbit. For $C_4$ an orbit of size four is necessary since every smaller orbit has the involution in its kernel. In the full case every part has size at least four, and the part containing that four-point zero orbit has size at least six.

For the constructions, choose $H\le G$ of order two. In each part use one positive orbit $G/H$, labeling $xH$ by $xH$. For the free row use $G$ instead and label $x$ by $xH$. Let $q$ be the positive orbit size, either two or four. In the uniform case add one orbit with empty labels in each part, with the same action. For the faithful row modify the first part by adding an empty-labeled orbit in the partial case or replacing its empty-labeled orbit in the uniform case. Use $G/K$ with $K\ne H$ of order two for $V_4$, and $G$ for $C_4$. The common kernel is then trivial, since $H\cap K=\{1\}$ for the two distinct order-two subgroups of $V_4$.

Take every allowed transversal whose labels cover $G$. Two positive orbits together cover every edge. A union of orbits of cost below $2q$ misses two positive orbits in distinct parts and, in the uniform case, leaves a vertex in the remaining part. Use complementary cosets in the two orbits to obtain a missed edge. Hence $\tau_G=2q$.
Selecting all vertices labeled $H$ costs $3q/2$ and covers. For a matching of that size, pair the $q/2$ vertices labeled $H$ in each part with the $q/2$ vertices of the other coset in the next part cyclically. In the uniform case complete those edges with distinct empty-labeled vertices of the third part. Thus $\tau=3q/2$.
\end{proof}

\subsection{An obstruction for prescribed groups}
\begin{thm}\label{odd}

For $r=3$ and odd $N\ge3$, a prescribed group of order $N$ attains either minimum in Theorem~\ref{minimum} if and only if it is cyclic. For $r=3$ and any noncyclic group $G$ of odd order $N\ge3$, every extremal instance with this group has at least $6Ns$ vertices when partial transversals are allowed and at least $6NB$ vertices when only full transversals are allowed.

\end{thm}
\begin{proof}

The first two steps apply for $r=3$ and $N\ne4$. Use the sets $S_v$ from the proof of Theorem~\ref{minimum}. The \emph{type} of a set is its orbit under left translation in $G$.

\key{Forced partitions.} Take integers $0\le j_i\le s$ with $\sum_i j_i=N$. Selecting all vertices in part $i$ of label strictly greater than $j_i$ costs
\[
 \sum_i \bigl((s-j_i)c+t_i\bigr)=b-c<b .
\]
The selection is invariant because the action preserves each part. Some edge is missed, and the sets $S_v$ on this edge have union $G$. Their total size is at most $N$, so they partition $G$ after empty sets are discarded. Equality of the sum of the sizes with $N$ forces each positive $j_i$ to occur in the corresponding part. This argument also permits prescribing one vertex orbit $O$ at a single positive level $j_i$. Select in addition all other vertices of that level in that part. The cost is still $b-|O|<b$, so the missed edge must use $O$.

\key{Two complementary levels.} Assume $c=N$. If $1\le j,N-j\le s$ and $\gcd(j,N)=1$, the stabilizer argument gives just one free orbit at each of these levels in each part. The partition $(j,N-j,0)$ shows that the type at level $j$ in one part is complementary to the type at level $N-j$ in either other part. Using the third part as a common comparison shows all three level-$j$ types agree. Complements commute with left translation.

\key{Odd order.} Write $N=2m+1$. Then $s=\lceil4m/3\rceil\ge m+1$. Apply the preceding paragraph to $j=m$ and choose a representative $A$ of the common type. The partition $(m,m,1)$ gives disjoint translates of $A$, say $xA$ and $yA$. Left multiplication by $x^{-1}$ gives $A\cap gA=\varnothing$ with $g=x^{-1}y$. Each cycle of left multiplication by $g$ has odd length $q=\operatorname{ord}(g)$ and contains at most $(q-1)/2$ elements of $A$. Consequently
\[
 (N-1)/2=|A|\le (N-N/q)/2 .
\]
Thus $q=N$. For $N\ge5$ this last implication is also the two-element near-factor observation of \cite[Prop.~1 and Ex.~3]{near}. If $z$ is the missing element, then $\{1,g\}(Az^{-1})=G\setminus\{1\}$ with unique representations. Conversely a cyclic group suffices by Theorem~\ref{minimum}. If $G$ is noncyclic, the impossibility of $c=N$ together with $N\mid c$ forces $c\ge2N$, giving both doubled lower bounds. \end{proof}

\key{An even-order check.} For $G=(\Z/2\Z)^k$, $N=2m\ge8$, again $c=N$ is impossible. Here $m+1\le s$ and $\gcd(m-1,N)=1$. The common level-$(m-1)$ type has a representative $A$. Using $(m-1,m-1,2)$ gives disjoint $A,A+g$ and a remaining pair $P$. Translation by $g$ exchanges the two large sets, so $P$ has difference $g$. Using $(m+1,m-3,2)$ and forcing that same pair orbit in the same part puts a translate of $P$ inside the complement of the first set, hence inside a translate of $A$. This contradicts $A\cap(A+g)=\varnothing$. The same twofold size lower bound follows.

\section{Two groups of order nine}\label{plane}
\begin{thm}\label{nine}

For $r=3$ and $G=C_3\times C_3$, the minima among extremal instances are exactly $324$ and $540$. For $C_9$ they are $162$ and $270$. Both groups achieve $10/7$. The first size in each pair allows edges to miss parts, and the second requires every edge to meet all three parts.

\end{thm}
\begin{proof}
Here $s=6$ and $B=10$. The cyclic case follows from Theorem~\ref{minimum}. For $C_3^2$ we attain both doubled lower bounds in Theorem~\ref{odd}. We give direct certificates for both cover numbers.

\key{Two chains of sets.} Number the points of $G$ by $3i+j$ for $(i,j)\in\mathbb F_3^2$. All translations act by coordinatewise addition modulo three. A mask $b$ denotes the set of points $k$ for which the coefficient of $2^k$ in the binary expansion of $b$ is one. Let $P_{a,j}$ be the set of size $j$ in row $a$ of this table.
\begin{center}
\begin{tabular}{@{}crrrrrrr@{}}\toprule
Row $a$ / size $j$ &0&1&2&3&4&5&6\\\midrule
0 &0&1&9&11&27&118&126\\
1 &0&1&12&14&78&79&125\\\bottomrule
\end{tabular}
\end{center}
Each set embeds by translation in the next set in its row. For the six consecutive steps use the translations $(0,0,0,0,1,0)$ in row zero and $(0,2,0,0,0,3)$ in row one. Embeddings compose. In particular, if $U+t\subseteq V$, then $U+u\subseteq V+(u-t)$.

\key{Orbits.} In each of the three parts, use a separate free orbit for every pair $(a,j)$ with $1\le j\le6$, including both singletons. The vertex indexed by $u\in G$ has label $u+P_{a,j}$. In the uniform version add eight free orbits of empty labels per part. Use every partial transversal whose labels have union $G$ in the first case, and only full such transversals in the second. Translation of the indices preserves the edges. Selecting vertices with label containing the origin gives a cover of size $3\cdot2\cdot(1+\cdots+6)=126$.

\key{The ordinary optimum.} Write $X_j=P_{0,j}$ and $Y_j=P_{1,j}$, treating the two singleton positions as distinct. The symbol $\circ$ denotes an omitted part. Each column below gives one position per part and, below it, the shifts of their labels. The shifted sets partition $G$.
\begin{center}
\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccc@{}}\toprule
$(X_1,X_2,Y_6)$ & $(Y_1,Y_2,X_6)$ & $(\circ,X_4,Y_5)$ & $(\circ,Y_4,X_5)$ & $(X_3,X_3,X_3)$ & $(Y_3,Y_3,Y_3)$ \\
$(0,2,4)$ & $(0,2,5)$ & $(0,0,8)$ & $(0,0,3)$ & $(0,4,8)$ & $(0,3,6)$ \\
\bottomrule\end{tabular}
\end{center}
Take the three cyclic rotations of each of the first four columns, moving shifts with positions. Use each of the last two columns once. In these $14$ triples every orbit with nonempty labels (a positive orbit) occurs exactly once. In the uniform version fill the two omissions in each part with distinct empty-label orbits at shift zero. Translating each triple simultaneously by all nine group elements gives $126$ disjoint edges, since the orbits are free. Hence $\tau=126$.

\key{The invariant optimum.} In parts one, two and three take all orbits with label size exceeding $1,2,5$, respectively. The $10+8+2=20$ orbits form a cover since $1+2+5<9$. Suppose some invariant cover used at most $19$ orbits. At least $36-19=17$ positive orbits lie outside it. Mark any $17$ of them. No partial transversal using only marked orbits can supply labels with union $G$. Indeed, in the uniform version each part has $20$ orbits, so we could fill every omitted part with an arbitrary vertex outside the cover.

Choose a part $P$ with the fewest marks, say $b\le5$. The other parts $Q,R$ together have exactly $24-(17-b)=7+b$ unmarked positive positions. We will force at least $8+b$ by pairing positions.

Say $P$ supplies $A$ if a label in a marked orbit contains $A$. We can instead omit $P$ and take $A=\varnothing$. Given the indicated supply, an entry $UV^{xy}$ in the table means that placing $U+x$ in $Q$ and $V+y$ in $R$ gives
\[
 A\cup(U+x)\cup(V+y)=G,
\]
where $x,y$ are single digits and omissions contribute the empty set. In the row headed $X_2,Y_2$, use $A=X_2$ for the first three entries and $A=Y_2$ for the last three. The witness in $P$ may be reused. For example, $X_3X_3^{48}$ in the $X_3$ row gives $\{0,1,3\}$, $\{4,5,7\}$ and $\{8,6,2\}$.

At least one of the specified positions in $Q,R$ must be unmarked. For $U\ne V$ also exchange $Q$ and $R$, carrying each shift with its position. In each row no actual position in either part occurs twice after these exchanges. The last column counts the resulting disjoint constraints. An entry with an omission forces one position in each part to be unmarked.
\begin{center}
\small\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}c*{7}{c}r@{}}\toprule
$P$ supplies & \multicolumn{7}{c}{Pairs in $Q,R$} & Bound \\
\midrule
$\circ$ & $X_6Y_3^{06}$ & $X_5Y_4^{06}$ & $X_4Y_5^{08}$ & $X_3Y_6^{05}$ & & & & 8 \\
$\{0\}$ & $X_6Y_2^{52}$ & $X_5Y_3^{63}$ & $X_4Y_4^{40}$ & $X_3Y_5^{84}$ & $X_2Y_6^{24}$ & & & 10 \\
$X_2$ & $X_3X_5^{70}$ & $X_6Y_2^{52}$ & $X_4Y_3^{73}$ & $Y_4Y_4^{78}$ & $X_2Y_5^{18}$ & $X_1Y_6^{15}$ & & 11 \\
$Y_2$ & $X_4X_4^{46}$ & $X_1X_6^{13}$ & $X_5Y_2^{37}$ & $X_3Y_4^{73}$ & $Y_3Y_5^{27}$ & $X_2Y_6^{13}$ & & 11 \\
$X_2,Y_2$ & $X_4Y_3^{73}$ & $X_2Y_5^{18}$ & $X_1Y_6^{15}$ & $X_6Y_1^{31}$ & $X_5Y_2^{37}$ & $X_3Y_4^{73}$ & & 12 \\
$X_3$ & $X_3X_3^{48}$ & $X_2X_5^{55}$ & $X_6Y_1^{32}$ & $X_4Y_3^{48}$ & $Y_2Y_4^{58}$ & $X_1Y_5^{48}$ & $\circ Y_6^{05}$ & 13 \\
$Y_3$ & $X_2X_4^{64}$ & $X_5Y_1^{36}$ & $Y_3Y_3^{36}$ & $X_3Y_4^{73}$ & $Y_2Y_5^{18}$ & $X_1Y_6^{05}$ & $\circ X_6^{03}$ & 13 \\
\bottomrule\end{tabular}
\end{center}
For $b=0$ use the first row. For $b=1,2$ any mark supplies $\{0\}$. A mark of size at least three supplies $X_3$ or $Y_3$ by the chain embeddings, giving $13\ge8+b$. Otherwise, for $b\ge3$ the marks lie among $X_1,Y_1,X_2,Y_2$. Three marks supply at least one of the two doubletons and four supply both, giving $11$ and $12$, respectively. In every case we have the required contradiction.

Thus $\tau_G=20\cdot9=180$. Both examples have ratio $180/126=10/7$ and the claimed orders $3\cdot9\cdot12=324$ and $3\cdot9\cdot20=540$.
\end{proof}

\lead{Why three parts matter}
With six parts even the noncyclic group $G=(\mathbb Z/3\mathbb Z)^2$ attains both general minima in Theorem~\ref{minimum}. Here $s=3$ and $B=10$. Keep the point numbering above, and write a string of digits for the set of those points, so $013=\{0,1,3\}$. For each part choose a nested chain of sets of sizes $1,2,3$. Each set $S$ gives one free orbit with vertex labels $u+S$ indexed by $u\in G$. The top set is $T=013$ in every part. The pairs are $P,P,Q,Q,R,R$ in order, where $P=01$, $Q=03$, $R=13$. Take any singleton inside the designated pair. Use all partial transversals with label union $G$, or add seven empty-label free orbits per part and use only full transversals with label union $G$.

Any choice of sizes from $0$ through $3$ summing to nine admits translates partitioning $G$. Indeed, the following partitions realize the patterns $TTT$, $TPPQ$ and $TPQR$, respectively:
\[
 (013,457,268),\qquad (013,45,67,28),\qquad (013,67,58,24).
\]
Since the three points of $T$ are affinely independent, their permutations extend to affine automorphisms, permuting the three pair directions and preserving the translation class of $T$. For two triangles split the third into a prescribed pair and a singleton or into singletons. With one triangle and three pairs the multiplicities are $2+1$ or $1+1+1$. With none, split the triangle in the second partition to obtain four pairs of multiplicities $2+2$ or $2+1+1$ and a singleton. In either case any smaller multiset of pairs, with each direction used at most twice, extends to one of these patterns. Split the extra pairs into singletons. Finally assign the blocks to the prescribed parts of the corresponding types.

Deleting fewer than ten orbits leaves maximum available sizes summing to at least nine, since reducing a maximum by one costs at least one orbit. Reduce the sizes to sum to nine, use the partition and then enlarge each nonempty block along its translated chain to the surviving maximum. In the full version every part still has a vertex to fill any unused position. Thus $\tau_G\ge90$. The labels containing zero give $\tau\le36$, and a whole part in the full version or all positive orbits above levels $(2,2,1,1,1,1)$ in either version gives $\tau_G\le90$.
For a direct matching, use the $TTT$ partition on parts $1,2,3$ and again on $4,5,6$. Next take the pairs $67,58,24$ in parts $1,3,5$ and singletons $0,1,3$ in parts $2,4,6$, then interchange these two lists of parts. Each positive orbit occurs once. Fill omissions with unused empty orbits in the full version. All nine translates of these four edges give $36$ disjoint edges, so the ratio is $5/2=C(6,9)$. The two orders are $162$ and $540$.

\section{A projection preserving all optimal covers}\label{sparse}

For a subgroup $A$ and integer edge demands $w_e\ge0$ write $\tau_A(H,w)$ for the minimum sum of $A$-invariant nonnegative integer labels satisfying $\sum_{v\in e}a_v\ge w_e$. At unit demand any optimum is binary. For a projection $\pi$ mapping each edge bijectively to its image, put $(\pi^*w)_E=w_{\pi(E)}$ and $(\pi^*a)_x=a_{\pi(x)}$. Berge girth is half the girth of the bipartite incidence graph, with infinite girth for forests.

\begin{thm}[Transfer]\label{transfer}
Let a finite group $G$ act by automorphisms on a finite $r$-uniform hypergraph $H$, $r\ge2$. Assume every edge meets each $G$-orbit at most once. For each integer $g\ge2$ there is an $r$-uniform $K$ of Berge girth greater than $g$, with a free $G$-action and an equivariant projection $\pi$ onto $H$ of constant vertex fibre size $m$, surjective on edges. Every lifted edge maps bijectively onto its image. The maximum degree is bounded in terms of $H,G$ only.

Simultaneously for all $A\le G$ and all integer demands $w\ge0$,
\[
 \tau_A(K,\pi^*w)=m\tau_A(H,w).
\]
The optimal $A$-invariant labelings upstairs are precisely the pullbacks of optimal $A$-invariant labelings downstairs. If an $A$-invariant feasible nonnegative integer labeling $z$ upstairs has excess $t=\sum z-m\tau_A(H,w)<m$, then some optimum $b$ downstairs satisfies $\|z-\pi^*b\|_1\le3t$.
\end{thm}

The order of the quantifiers matters. The projection is fixed before $A$, $w$, or a feasible labeling is specified. The demands need not be invariant. The orbit condition is automatic for the part-preserving actions of Theorem~\ref{main}.

\lead{Exact optima without stability}
For $m\ge2$, take the trivial group and project the two sides $X,Y$ of a cycle $C_{2m}$ onto the endpoints of one edge. For any integer demand $w\ge0$, summing the edge inequalities gives cost at least $mw$. Equality forces every edge tight, so the optima are precisely the pullbacks of $(a,w-a)$ for integers $0\le a\le w$.

Now take $w=1$ and $m=2q+1$, $q\ge1$. For $q$ consecutive vertices $S$ in the cyclic order on $X$, we have $|N(S)|=q+1$. The cover $(X\setminus S)\cup N(S)$ has excess $1<m$ and distance $q+(q+1)=m$ from each optimum. Its complement is a balanced independent set as in \cite[preprint, Lemma~3.1]{ASSW}. These connected cycles have unbounded girth. Preserving the optimum and all minimizers for every demand therefore does not imply stability for a given projection. Theorem~\ref{transfer} asserts the existence of a suitable projection.

The construction is related to sparse incomparability \cite{NZ,Kun} and to large-girth reductions for maximum coverage \cite[Thm.~3.1]{CKL}. The two cases of a set spread across parts and one close to a single part already occur in Bollob\'as and Sauer \cite[proof, part~(iii)]{BS}. In the bounded-degree construction of Emden-Weinert, Hougardy and Kreuter \cite[author version, proof of Lemma~2.3(c)]{EHK}, the only independent sets of the common colour-class size in the output of ALTER are the colour classes themselves. Taking complements gives the unit-demand conclusion for minimum covers over $K_k$ with the trivial group. Hajiabolhassan and Zhu \cite{HZ} use expansion at two scales to force homomorphisms to pointed targets to factor through a projection. For their graph construction, Lin and Zhu \cite[proof of Lemma~7]{LZ} show that every maximum independent set is a union of full fibres over a maximum independent set. Taking complements gives the corresponding statement for minimum vertex covers. In the distinct setting of finite factor-graph covers, Ruozzi and Tatikonda \cite[arXiv, Thm.~VII.3 and Cor.~VII.4]{RT} relate preservation of optima and uniqueness to integrality properties of the MAP linear program. Our projection handles all subgroups and all nonnegative integer edge demands simultaneously and controls near-optimal labelings. Here tight edges provide a constraint at each positive coordinate. Counting the deficits one unit at a time allows unbounded integer demands.

\subsection{Construction and expansion}

\lead{Free action and quotient} Replace each vertex $v$ by $(v,s)$ for $s\in G$, with action $a(v,s)=(av,as)$. Include every choice of one copy per endpoint above every edge. Denote the result by $F$ and put $h=|V(F)|$. Edges still meet each orbit at most once. Form $Q$ with one vertex per vertex orbit and one labeled edge per edge orbit of $F$. Retain parallel edges. For any quotient incidence and any chosen vertex above it, there is exactly one incident edge in that orbit. Indeed an edge has just one vertex in the given orbit, and exactly one group element translates it to the chosen vertex by freeness.

\lead{Independent matchings} Replace each labeled edge of $Q$ by $L$ distinguishable copies and let $J$ be the resulting incidence graph. Its edge nodes are distinct, so $J$ is simple. Replace each node by $n$ copies and each incidence independently by a uniform perfect matching. Each quotient edge now carries $L$ independent perfect $r$-partite matchings on index sets $[n]$. Conditional on the bijection at any anchor endpoint, the other relative bijections are independent uniform permutations.

\lead{Pullback} For every edge of $F$ take the same index tuples as for its quotient edge, keyed by endpoint orbit. This defines $K$ on $V(F)\times[n]$, initially keeping all edge nodes. The action fixes the last index. The composite projection to $H$ has $m=n|G|$. Its degree bound is $L|G|^{r-1}\Delta(H)$. We fix $L$ independently of $g$.

Write $[n]=\{1,\ldots,n\}$. Put $\beta=2h(r-1)$ and fix $0<\rho<1/(4\beta)$. For sufficiently large fixed $L$ the following properties hold with probability tending to one, for the union of the $L$ matchings at each labeled quotient edge. Each endpoint carries its own copy of $[n]$.

\lead{Large boxes} Any sets of at least $\rho n$ indices at the $r$ endpoints contain a matching tuple. Expose $\lfloor\rho n/2\rfloor$ selected anchor indices per matching. At each exposure the conditional probability of a hit is at least $(\rho/2)^{r-1}$. For a fixed edge the failure probability is at most
\[
 2^{rn}\left(1-(\rho/2)^{r-1}\right)^{L\lfloor\rho n/2\rfloor}=o(1).
\]

\lead{Small anchor sets} For any choice of anchor endpoint, given $1\le a\le\rho n$ anchor indices and at most $\beta a$ forbidden indices in total at the other endpoints, some tuple through a selected index avoids every forbidden index. Expose all $a$ indices in each matching. The conditional probability of hitting a forbidden index is at most $\beta a/(n-a+1)\le2\beta a/n$. The number of choices is at most
\[
 \binom na\sum_{j\le \beta a}\binom{(r-1)n}{j}\le
 (\mathrm e rn/a)^{(\beta+1)a}.
\]
Here $\sum_{j\le k}\binom Mj\le(\mathrm e M/k)^k$ follows by weighting with $(k/M)^j$. Hence the failure probability per edge and anchor is at most $\sum_{1\le a\le\rho n} q(a/n)^a$, where
$q(x)=(\mathrm e r/x)^{\beta+1}(2\beta x)^L$. Choose $L>\beta+1$ so large that $q(\rho)<1$ and the large-box estimate holds. Each term tends to zero for fixed $a$ and is dominated by $q(\rho)^a$. The number of quotient edges and anchors is fixed, so dominated convergence followed by a finite union bound gives the assertion.

\lead{Short cycles}
For fixed $g$, the counts of cycles of lengths $3\le j\le 2g$ in the random lift converge jointly to independent Poisson variables, by Greenhill, Janson and Ruci\'nski \cite[Lemma~5.1]{GJR}. The lemma allows irregular bases. The regularity assumption in that reference is imposed only after Lemma~5.1. Apply it separately to the nontrivial connected components of $J$, whose lifts are independent. Writing $w_j$ for the number of rooted oriented closed walks of length $j$ in $J$ without immediate reversal, including at the join, the limiting probability of no such cycle is
\[
 \exp\left(-\sum_{j=3}^{2g}\frac{w_j}{2j}\right)>0 .
\]
For fixed $g$ this positive limit dominates the $o(1)$ probability of expansion failure. The events need not be independent. Fix a lift $J_n$ satisfying all three conditions.

The incidence graph of $K$ covers $J_n$. The map keeps the index and sends the vertex or edge of $F$ to its orbit, retaining the copy number in $[L]$ for an edge. At an edge node the endpoint orbits are distinct. At a vertex node, each labeled incidence determines a unique incident translate and the matching determines its index. This gives local bijectivity on both sides. A cycle projects to a non-backtracking closed walk containing a cycle no longer than itself. Thus $K$ has Berge girth greater than $g$. In particular there are no repeated hyperedges, which would give incidence cycles of length four. The projection to $H$ itself need not be a graph covering on incidence graphs.

\subsection{Recovering an optimum}
\begin{proof}[Completion of the proof of Theorem~\ref{transfer}]

Fix any $A\le G$, any $w$ and any feasible $A$-invariant nonnegative integer labeling $z$ upstairs, with no restriction on its total cost. We can replace each $w_e$ by $\max_{a\in A} w_{ae}$, since an invariant labeling has equal sums on $E$ and $aE$, and $\pi(aE)=a\pi(E)$, with the same argument downstairs. Assume these demands are $A$-invariant.

For each $x=(v,s)\in V(F)$ let $u_x$ be the $\lceil\rho n\rceil$-th smallest of the $z_{x,i}$. These labels are $A$-invariant and feasible on $F$. Otherwise use indices of value at most $u_x$ at each endpoint of a violated edge and apply the large-box property. Now $c_v=\min_s u_{(v,s)}$ is feasible on $H$ because all combinations of copies occur in $F$. It is $A$-invariant. Choose a coordinatewise minimal $A$-invariant integer feasible labeling $b\le c$.

If $b_v>0$, some edge through $v$ is tight for $b$. Otherwise reduce by one on $Av$. All affected edges have integer slack at least one by invariance and meet $Av$ only once. This contradicts minimality. Fix one such tight edge $e_v$ for each positive $v$. For $x=(v,s)$ use its copy $\{(u,s):u\in e_v\}$ in $F$. The common copy coordinate $s$ is allowed because all combinations occur in $F$. This choice is only for counting and need not be equivariant.

\lead{Counting deficits locally}
For each cell $x=(v,s)$ write $P_x,D_x$ for the sums of the positive and negative parts of $z_{x,i}-b_v$ over $i$. Put $P=\sum_xP_x$ and $D_-=\sum_xD_x$. Let $\Delta_2$ be the maximum degree of the simple graph joining two distinct vertices of $H$ when they lie in a common edge.

Fix $x=(v,s)$ with $b_v>0$. For $k\ge1$ let $a_k$ count indices at $x$ with deficit at least $k$. Then $a_k\le\lceil\rho n\rceil-1<\rho n$, since $b_v\le u_x$. For each $k$ forbid at each other endpoint of the chosen copy of $e_v$ those indices with excess at least $j=\lceil k/(r-1)\rceil$. If $a_k>0$, more than $\beta a_k$ indices must be forbidden in total. Otherwise small-set expansion gives a tuple with deficit at least $k$ and compensating excess at most $(r-1)(j-1)<k$, contradicting feasibility on this tight edge. For $a_k=0$ the non-strict lower bound $\beta a_k$ is automatic. Sum over all $k\ge1$. A positive excess of $p$ at another endpoint is counted for exactly $1\le k\le(r-1)p$. Hence
\[
 \beta D_{(v,s)}\le (r-1)\sum_{u\in e_v\setminus\{v\}}P_{(u,s)} .
\]
Cells with $b_v=0$ have zero deficit. Each $P_{(u,s)}$ occurs for at most $\Delta_2$ choices of $v$ and only for the same $s$. Consequently
\[
 D_-\le\frac{(r-1)\Delta_2}{\beta}P\le P/2,
\]
where the last inequality uses $\Delta_2\le |V(H)|-1\le h$ and $\beta=2h(r-1)$.
With $\Delta=\sum_v b_v-\tau_A(H,w)$ a nonnegative integer, $t=m\Delta+P-D_-\ge m\Delta+P/2$. Pullbacks are feasible, giving the optimum formula. If $t<m$, then $\Delta=0$ and $P+D_-\le3t$. At $t=0$ this gives the exact inverse-image assertion. \end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Apply Theorem~\ref{transfer} to the uniform $\widetilde F$ of Section~\ref{sharp} at unit demand for the trivial and cyclic subgroups. For the denominator maximum apply it separately to the uniform $F$ with the trivial group and constant demands $1,N$. In each application both costs scale by the same factor. Pull the parts back along the projection. The starting examples depend only on $r,N$, so the degree bounds are independent of the desired girth.
\end{proof}

\subsection{Stability and its limits}
\begin{cor}\label{degree}

For each fixed $\varepsilon>0$ one can replace $3t$ in Theorem~\ref{transfer} by $(1+\varepsilon)t$, allowing the degree bound to depend also on $\varepsilon$. The same projection works for all subgroups and all demands as before. The degree can be bounded by
\[
 O_{r,|G|,\Delta(H)}\left((1+1/\varepsilon)^{r-1}\log(2+1/\varepsilon)\right).
\]

\end{cor}
\begin{proof}

Put $C_0=(r-1)\Delta_2$ and use $\beta=\lceil(1+2/\varepsilon)C_0\rceil$ in the expansion estimates. Choose $\rho=1/(8\beta)$. The construction precedes the choice of $A,w,z$. Once both expansion conditions hold, the deterministic argument applies to every such choice. It gives
\[
 D_-\le (C_0/\beta)P,\qquad
 t=m\Delta+P-D_-\ge m\Delta+(1-C_0/\beta)P.
\]
Thus $t<m$ implies $\Delta=0$ by integrality, and
\[
 \|z-\pi^*b\|_1=P+D_-\le\frac{\beta+C_0}{\beta-C_0}t\le(1+\varepsilon)t.
\]
For the degree estimate it suffices to test boxes with exactly $u=\lceil\rho n\rceil$ indices at each endpoint. There are at most $(\mathrm e n/u)^{ru}$ such boxes. The logarithm of the large-box failure bound divided by $n$ has limit superior at most
\[
 r\rho\log(\mathrm e/\rho)- L(\rho/2)^r.
\]
A sufficiently large multiple of $\beta ^{r-1}\log(2\beta)$ for $L$, rounded up, makes this negative and also gives $L>\beta+1$ and $q(\rho)=(8\mathrm e r \beta)^{\beta+1}4^{-L}<1$. The claimed bound follows from $\Delta(K)\le L|G|^{r-1}\Delta(H)$. Since $\Delta_2\le (r-1)\Delta(H)$, the implied constant can depend only on $r,|G|$ and $\Delta(H)$. The lift size may still depend on $H$ and $g$. \end{proof}

\lead{A necessary degree for graphs}
The logarithm in Corollary~\ref{degree} is needed already for $r=2$. Take $H=K_{2,2}$ with the trivial group, and let the integer $D_0$ bound the maximum degree for all girths at a fixed $\varepsilon>0$. For unit demands the two sides are the only optimal covers downstairs. Their pullbacks are the only optima upstairs. There is no isolated vertex, since it could be dropped from one side. A leaf could be exchanged for its only neighbor to give a third optimum. Thus $K$ has a cycle, so $4m>g$ and $m$ tends to infinity with $g$.

On the \emph{same} projection give just one base edge demand one and all others demand zero. The only edges of positive demand run between the two endpoint fibres. The fibres themselves, each of size $m$, are now the only optimal covers. Put $x=\varepsilon/(2+2\varepsilon)$ and $a=\lfloor xm\rfloor+1$. For large $m$ we have $a<m/2$. If two $a$-sets, one in each fibre, have no edge between them, their complement within these fibres is a cover of excess $m-2a<m$ and distance $m$ from either optimum. Stability would force $m\le(1+\varepsilon)(m-2a)$, contradicting $a>xm$.

Count such empty pairs as in the study of bipartite independence numbers \cite{ASSW}. See also Chakraborti \cite[arXiv, Thm.~1.1]{Cha} for the asymptotic bi-hole bound and Dhawan \cite[arXiv, Thm.~1.5]{Dha} for balanced independent sets in uniform multipartite hypergraphs. The latter bounds concern the large-box condition alone. We give the short count for the two fibres here. A uniform $a$-set in the first fibre leaves fewer than $a$ vertices in the second fibre without a neighbor in that set. The expected number of such vertices is at least
\[
 m\,\frac{\binom{m-D_0}{a}}{\binom{m}{a}} .
\]
Divide by $m$ and let $g\to\infty$ with $\varepsilon,D_0$ fixed. Since $a/m\to x$, the binomial ratio tends to $(1-x)^{D_0}$, giving $(1-x)^{D_0}\le x$, hence $D_0\ge\log(1/x)/[-\log(1-x)]$. This matches the order $\varepsilon^{-1}\log(1/\varepsilon)$ for graphs as $\varepsilon\downarrow0$. Corollary~\ref{degree} gives only a sufficient bound for larger uniformities.

\lead{The boundary at $t=m$}
Fix $r\ge2$, the trivial group and unit demands. For $k\ge1$ form $H$ from the path $v_1,\ldots,v_{2k+1}$ by adding $r-2$ new private vertices to each edge. Its maximum degree is two. Summing the $2k$ edge inequalities gives cost at least $k$, attained by the even-indexed path vertices. At equality every edge is tight and all degree-one vertices have label zero. The first edge forces $v_2$, and successive edges force the unique alternating optimum. In the dual graph of \cite[\S3.1, Prop.~9]{HY} this amounts to the unique perfect matching of a path on $2k$ vertices.

The odd-indexed path vertices form a cover of cost $k+1$ disjoint from the optimum. For \emph{every} projection satisfying the conclusions of Theorem~\ref{transfer}, its indicator pulls back to a feasible labeling of excess $m$ at distance $(2k+1)m$ from the unique optimum. Indeed, the optimal-labeling conclusion makes the pullback of the even vertices the unique optimum. Edgewise bijectivity gives feasibility, and the common fibre size multiplies both the excess and the distance by $m$. Thus at $t=m$ no finite factor independent of $H$ works, even with $r$ fixed and $\Delta(H)=2$.

\lead{The orbit hypothesis}
Let $C_2$ interchange $x,y$ and fix $z_1,z_2,z_3$, with edges $\{x,y,z_i\}$ for $1\le i\le3$. Suppose the conclusion held with Berge girth greater than two. Take $A=C_2$. Under unit demand on any two edges and zero on the third, $\{x,y\}$ is an invariant optimum. Fix a two-point orbit $O$ above $\{x,y\}$. Unless some lift of one of the two demanded edges contains both points of $O$, deleting $O$ from the pullback leaves a feasible invariant cover of lower cost. Thus the base edges having a lift containing $O$ meet every pair of base edges. At least two distinct lifted edges contain $O$, a Berge cycle of length two. This rules out dropping the orbit hypothesis in general.

\section{Prescribing the group}\label{specified}
\subsection{Attainment by a free action}

Fix a particular group $G$ of order $N$. Call a left-translation orbit of subsets of $G$ a \emph{type} $u$. Write $s_u$ for the common cardinality in the orbit and $0$ for the empty type. Form an $r$-partite $r$-uniform hypergraph $U$ with one copy of every type in each part. A tuple of types is an edge if representatives of those types have union $G$. Write $\mathcal C$ for the covers of $U$ using no empty type. Taking every positive type gives such a cover.

\begin{prop}\label{LP}
With variables $z$ and $w_{iu}$ for $u\ne0$, the value $R_r(G)$ equals the optimum of the finite linear program
\[
 \max z,\qquad \sum_{i,u\ne0} s_u w_{iu}=1,\qquad
 w_{iu}\ge0,\quad 0\le z\le N\sum_{(i,u)\in C}w_{iu}\quad(C\in\mathcal C).
\]
It is attained by a free action on an $r$-uniform hypergraph.
\end{prop}
\begin{proof}
Let $X$ be a minimum cover in an instance $H$. Label $v$ by $S_v=\{a\in G:v\in aX\}$. Then $S_{av}=aS_v$, every edge has label union $G$, and $\sum_v|S_v|=N|X|$. Fill absent parts of an edge by empty types. Pulling back a member of $\mathcal C$ by vertex types gives an invariant cover. Thus if $w_{iu}$ is the number of vertices of type $u$ in part $i$ divided by $N|X|$, then $z=\tau_G(H)/|X|$ is feasible.

The polytope is nonempty, bounded and rational. The one-edge example with trivial action gives a feasible point with $z=1$. Take a rational optimum and clear denominators by $M$. In part $i$ use $Mw_{iu}$ free orbits of each positive type. In such an orbit index the vertices by $a\in G$ and label them $aS$ for a representative $S$ of that type. Repeated labels are allowed. In each part add more empty free orbits than the total number of positive orbits across all parts. Include all full transversals with label union $G$. The left action on indices preserves the edge set.

In an orbit of type $u$ exactly $s_u$ labels contain the identity. Selecting those vertices gives a cover of size $M$. If no edge existed, the set of all absent positive types would cover $U$ at zero cost, contradicting $z\ge1$. For an invariant cover call a type in a part full if every orbit of that type is selected, vacuously so for an absent type. All the positive orbits together already form a cover. Thus a minimum invariant cover cannot take all empty orbits in any part. Its full types cover $U$, since a missed tuple could be realized using unselected orbits. Conversely, every $C\in\mathcal C$ gives an invariant cover by taking all its types. Thus the invariant optimum is $Mz$, since the upper constraint for some $C$ is tight at the optimum. The ratio is therefore at least $z$, as required.
\end{proof}
Theorem~\ref{transfer} therefore also realizes $R_r(G)$ at arbitrarily large girth. This observation does not determine whether the group-specific value equals $C(r,N)$.

\subsection{Uniform approximation}

Call a family $\F\subseteq 2^G$ a downset if it contains $\varnothing$ and is closed under subsets. All downsets below are left-translation invariant. Define their positive-layer Lubell mass by
\[
 L(\F)=\sum_{j=1}^N \frac{|\F\cap\binom Gj|}{\binom Nj}.
\]
For any number $r\ge1$ of families, let $M_r(G)$ be the largest sum of masses of $r$ such downsets from which no choice of one member of each has union $G$. A family of all proper subsets and $r-1$ empty-only families give $M_r(G)\ge N-1$.

\begin{lem}\label{mass}
For $r\ge3$ and each $G$ of order $N\ge2$ we have
\[
 R_r(G)\ \ge\ C(r,N)-\frac{2N}{rd(d+1)}\bigl(M_r(G)-(N-1)\bigr).
\]
\end{lem}
\begin{proof}
Choose $k$ divisible by $\binom Nj$ for $1\le j\le d$. In each part put $Dk$ free orbits. Use $(D-d)k$ empty orbits. Here $1\le d\le N-1<D$. At each size $j=1,\ldots,d$ use $k/\binom Nj$ orbits represented by each $j$-subset, labeling and joining as in Proposition~\ref{LP}. An edge exists since $rd\ge N$. The identity cover costs $krd(d+1)/2$.

An invariant cover deletes whole orbits. If it deletes a part it costs at least $NDk\ge Nk(rd-M_r(G))$, since $M_r(G)\ge N-1$. Otherwise let $\F_i$ be the downward closure of all labels in surviving orbits of part $i$. A choice with union $G$ could be extended to a surviving edge. At size $j$ the fraction of surviving orbits among the $k$ is at most the layer density in $\F_i$, since each surviving orbit has a designated representative in $\F_i$ and each fixed $j$-subset was designated for exactly $k/\binom Nj$ orbits before deletion. At least $k(rd-M_r(G))$ positive orbits were deleted. Multiplying by $N$ and dividing by the identity cover cost proves the bound.
\end{proof}

\begin{thm}\label{asymptotic}
For fixed $r\ge3$, uniformly over all groups of order $N$,
\[
 0\le C(r,N)-R_r(G)=O_r(1/\log N).
\]
In particular $R_r(G)\to r/2$ along every sequence with $|G|\to\infty$.
\end{thm}
\begin{proof}
Let $\mu_p$ include elements independently with probability $p$. For a tuple as above every $\F_i$ is proper. Indeed, $G$ in one family and $\varnothing$ in the others would give a full union. Choose $p_i\in(0,1)$ with $\mu_{p_i}(\F_i)=1-1/(2r)$ by continuity. If $\sum p_i\ge1$, assign each element independently to class $i$ with probability $p_i/\sum p_j$. Each class lies in its family with probability at least $1-1/(2r)$ by downward closure. The union bound gives a valid partition with probability at least $1/2$, a contradiction. Thus $\sum p_i<1$.

The increasing complement of $\F_i$ is invariant under a transitive permutation group on the coordinates. For $x\ge0$ apply the Friedgut--Kalai theorem \cite{FK} in the form of \cite[Prop.~2.3]{EN} with $\varepsilon=e^{-x}/(4r)$. For $q=p_i+c(\log(2r)+x)/\log N\le1$ we have $\mu_q(\F_i)\le\varepsilon$, where $c$ is absolute. Indeed the initial mass of the increasing complement is $1/(2r)>\varepsilon$. Bound the integral up to $\min\{1,p_i+c\log(2r)/\log N\}$ by the length of that interval, then integrate the exponential tail on any remaining interval. Then
\[
 \frac{1+L(\F_i)}{N+1}=\int_0^1\mu_p(\F_i)\,dp
 \le p_i+\frac{c}{\log N}\left(\log(2r)+\frac1{4r}\right).
\]
The identity follows by integrating the binomial probabilities. Summing gives $M_r(G)\le N+1-r+O_r(N/\log N)$. Now use Lemma~\ref{mass} and $d\sim 2N/r$.
\end{proof}

\lead{Relation to weighted tests}
There is another route to the qualitative limit. We explain the deduction because only the quantitative estimate above uses our mass bound. In the weighted test of Guruswami, Sachdeva and Saket \cite[\S7 and Appendix A]{GSS}, take a rational gap instance with the specified fractional solution, a small rational perturbation $\delta>0$ and the edge distributions of their Lemma~7.3 perturbed as in their Definition~7.2. In their Appendix A the fractional labels satisfy $0\le x_v^*\le 2/r<1$, so for $0<\delta<1$ the biases $(1-\delta)x_v^*+\delta$ are strictly between zero and one. Index the test coordinates by $G$. The regular permutation action preserves the product weights and the edge support. For an invariant cover the indicator on each Boolean block, or its complement, has equal degree-$k$ truncated influences in all coordinates. Their sum is at most $k$ by Parseval, so each is at most $k/N$. Fix the soundness parameters before increasing $N$. By \cite[Lemma~7.7 and Thm.~7.8]{GSS}, the invariant cost is at least the normalized base cover number minus $\delta$, whereas a coordinate cover costs at most the normalized fractional value plus $\delta$.

The positive rational vertex weights can be cleared by making the corresponding number of twins and including all choices of twins on every edge. The group preserves twin indices. Vertices whose twins are all selected form a cover, invariant if the original selection was invariant. Thus the two optima scale equally. Choosing a gap close to $r/2$, then $\delta$ small and finally $N$ large yields the qualitative limit. The interpretation for invariant covers is a deduction from the test, independent of its hardness application.

\subsection{Equality for groups of order at most \texorpdfstring{$r+1$}{r+1}}

\begin{thm}\label{many}
For every group $G$ of order $N\ge2$ and every $r\ge\max\{3,N-1\}$ we have $R_r(G)=C(r,N)$. In particular, $R_{N-1}(G)=N/3$ for $N\ge4$.
\end{thm}
\begin{proof}
Use $s=\lceil 2(N-1)/r\rceil\in\{1,2\}$ and $B=rs-N+1$. In particular $s=2$ when $r=N-1$, even though $d=3$ there. Choose $k=1$ if $s=1$ or $N$ is even, and $k=(N-1)/2$ otherwise. In each part take $Bk$ free orbits with $k$ orbits of each size $1,\ldots,s$ and the rest labeled by the empty set. There is room since $B\ge N-1\ge s$. As in Proposition~\ref{LP}, index each orbit by $a\in G$, label its vertices by $aS$ for a fixed representative $S$ and take all full transversals with label union $G$. At size one use singleton representatives throughout. If $s=2$ and $N$ is even, use the pair $\{1,x\}$ for an involution $x$ of $G$, which exists by pairing inverses. If $s=2$ and $N$ is odd, use one pair $\{1,x_j\}$ for each inverse pair $\{x_j,x_j^{-1}\}$ of nonidentity elements. Labels containing the identity give a cover of size $krs(s+1)/2$. Deleting fewer than $Bk$ entire orbits will leave an edge. This gives $\tau_G\ge NBk$ and hence the required ratio by Theorem~\ref{main}. Every part retains an orbit. Let $w$ count active parts, those retaining a nonempty label. If $w\ge N$, assign a distinct part to each group element and translate its label to contain that element. Fill all remaining parts arbitrarily. For $s=1$ we have $k=1$. Deleting the nonempty labels from $r-w$ parts costs $r-w<B=r-N+1$, so $w\ge N$.

For $s=2$, it remains to consider $w<N$. Let $a_j$ count the parts retaining pair type $j$ and set $T=N-w$. Counting lost positive orbits and using $B=2r-N+1$ gives
\[
 2k(r-w)+kw-\sum_j a_j<Bk,\qquad \sum_j a_j>k(T-1).
\]
Since $a_j\le w$, we get $1\le T\le w$. We need $T$ disjoint pairs assignable to distinct supporting parts. The other $w-T=N-2T$ active parts can then cover the remaining points. For even $N$, the unique chosen type gives a perfect matching and $a_1\ge T$, settling this case.

We use the classical fact that every connected vertex-transitive graph of odd order has a matching missing only one vertex \cite[Thm.~1.1(a)]{ZS}. In particular a maximum matching can be translated to leave any prescribed vertex uncovered.

\lead{Odd order} Sort $a_1\ge\cdots\ge a_k$ and put
\[
 H_j=\langle x_1,\ldots,x_{j-1}\rangle,\quad q_j=N/|H_j|,\quad C_j=(N-q_j)/2.
\]
We build a matching with $C_{j+1}-C_j$ pairs of type $j$. Start with the trivial subgroup and a single hole. When $H_{j+1}$ properly contains $H_j$, join left cosets of $H_j$ in $H_{j+1}$ if they contain $a$ and $ax_j$ for some $a$. This simple graph has odd order and is transitive under left multiplication. To see connectivity, project the successive prefixes of a word in $H_j\cup\{x_j,x_j^{-1}\}$ to left cosets. A letter in $H_j$ leaves the coset unchanged and either other letter traverses an undirected edge. Every coset is reached. This argument requires no normality of $H_j$.

Use the matching fact on the coset graph. On each matched pair of cosets choose a witnessing edge $\{a,ax_j\}$. Translate the old matching inside each coset so its hole is the chosen endpoint, or an arbitrary point in the unmatched coset. If the old hole is $u$ and the target is $y$, left multiplication by $yu^{-1}$ places the copy in $yH_j$ with hole $y$, preserving all pair types. Joining the chosen holes gives a matching with one hole in $H_{j+1}$. When $H_j=H_{j+1}$ keep the old matching. Since $H_{k+1}=G$, every stage is eventually copied into all left cosets of its subgroup. At the moment $H_j$ is reached, all internal matching edges have types preceding $j$. Later stages duplicate these edges and add only later types. The final number of edges of types preceding $j$ is $q_j(|H_j|-1)/2=C_j$.

Retain the first $T$ pairs in type order. Whenever $T>C_j$, we claim $a_j\ge T-C_j$. Otherwise $a_i\le T-C_j-1$ for all $i\ge j$ by integrality and the ordering. Put $b=j-1$, $h=|H_j|$, $q=q_j$. Using $a_i\le w=N-T$ for the first $b$ terms gives
\[
\begin{aligned}
 0<\sum_i a_i-k(T-1)
 &\le b(N-2T+1)-(k-b)C_j\\
 &\le b(q-1)-(k-b)C_j\le0.
\end{aligned}
\]
Indeed $T\ge C_j+1$, $b\le(h-1)/2$, $C_j=q(h-1)/2$ and $k-b\ge1$. Assign the retained pairs in reverse type order. When a retained pair of type $j$ is assigned, at most $T-C_j-1$ parts have been used. Even if all of them support type $j$, a supporting part remains available.
\end{proof}

\subsection{A sufficient condition for equality}\label{join}

For invariant downsets let $\A\vee\B$ consist of all unions of one member from each. It is an invariant downset. For the given group consider
\[
 L(\A\vee\B)\ge L(\A)+L(\B)
 \quad\text{if}\quad L(\A),L(\B)\le(N-2)/2. \tag{J}\label{J}
\]
\begin{prop}\label{reduction}
Condition \eqref{J} is equivalent to $M_3(G)=N-1$. It implies $M_k(G)=N-1$ for every $k\ge1$ and hence $R_r(G)=C(r,N)$ for every $r\ge3$.
\end{prop}
\begin{proof}
Suppose \eqref{J} holds. In any list admitting no full union, discard empty-only families. For zero or one remaining family the bound is immediate. For two, take a uniform $i$-set and its complement. At most one of the two sets belongs to its assigned family. Sum over $1\le i<N$.

With at least three positive masses every family contains all singletons by transitivity, and none contains an $(N-1)$-set. Sort the masses increasingly. Disjoint uniform sets of sizes $i,N-1-i$ cannot belong respectively to the second and third families, since the first supplies the last point. Summing for $1\le i\le N-2$ bounds their combined mass by $N-2$. The two smallest masses thus each satisfy the premise of \eqref{J}. Merge those families by $\vee$ and repeat. No full union appears and the mass cannot decrease.

Conversely let $\mathcal D=\A\vee\B$. If $G\in\mathcal D$ the conclusion is immediate. Otherwise $\mathcal D^*=\{T:G\setminus T\notin\mathcal D\}$ is an invariant downset of mass $N-1-L(\mathcal D)$ by complementation. The three families $\A,\B,\mathcal D^*$ admit no full union. Indeed, $A\cup B\cup T=G$ gives $G\setminus T\subseteq A\cup B\in\mathcal D$, so downward closure excludes $T$ from $\mathcal D^*$. The bound on $M_3(G)$ proves \eqref{J}. Apply Lemma~\ref{mass}.
\end{proof}

\section{Further questions}
Does $R_r(G)=C(r,|G|)$ hold for every finite group of order at least two? Condition~\eqref{J} suffices. Failure of this condition would leave open the possibility that other weights in Proposition~\ref{LP} realize equality. Even when the maximum is known, determining the smallest instance for a prescribed group can be a different problem, as Theorem~\ref{nine} illustrates. Further questions concern the minimum size at a given girth and the classification of extremal examples.

\section*{Verification and research methods}
The proofs require no computer enumeration. Supplement~S1 checks the small examples, the orbit pairs and matching in Section~\ref{plane}, and finite cases of the layer and stability arguments. Separate programs verify the cover numbers of four order-nine examples. For $C_3^2$ a check of $4096$ choices in one part reduces the lower bound to forced orbits and bipartite matchings. The general size bounds require Theorems~\ref{minimum} and~\ref{odd}. To run these checks from the source directory with Python 3.10 or later, use \texttt{python3 -IB anc/computation/verify.py main.tex}.

The Lean 4.24.0 supplement verifies selected results, including the numerical bounds and equality constructions of Theorem~\ref{main} without the girth condition. In \texttt{anc/lean}, see \texttt{README.tsv} for replay instructions and \texttt{COVERAGE.tsv} for a claim-by-claim account. The large-girth existence argument, the full statement of Theorem~\ref{transfer} and parts of the prescribed-group analysis still rely on the proofs here.

\lead{Contributions and use of generative AI}
Ce Shen coordinated the project, provided computing resources, set review priorities and facilitated access to the literature. AI systems led the mathematical investigation, proof development and writing.
OpenAI ChatGPT was used extensively for literature searches, mathematical reasoning, programming, drafting and revision. Two local Qwen3.8-Flash-Next configurations proposed the odd path and the cycle, respectively. The latter also recomputed invariant cover numbers for two existing order-nine examples. AI-assisted analysis extended the path argument, simplified the cycle and supplied the pairing proof. OpenAI Codex assisted with review and formalization and contributed the six-part example, a local deficit estimate and the extended range in Theorem~\ref{many}. An AI system involved in the initial implementation also participated in a later review in a separate computing environment. The verification scripts run without language models. No independent human verification is claimed.

\begingroup\fontsize{9.5pt}{11.1pt}\selectfont\endgroup
\end{document}